\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The sharp Markov type 2 constant for trees}}
\title{The sharp Markov type 2 constant for trees}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
The optimal universal Markov type $2$ constant of trees with positive
edge lengths is $2\sqrt{2}$. The upper bound follows from an energy
estimate for the expected excess of a running maximum along a reversible
Markov chain. For sharpness we use a biased walk on a finite regularly
branching tree. Geometrically increasing edge lengths compensate for
the decay of the stationary mass of successive levels.
\end{abstract}

\section{Introduction}
Let $P$ be a stochastic matrix on a finite set $I$ and let $\pi$ be a
probability vector with $\pi_iP_{ij}=\pi_jP_{ji}$ for all $i,j$.
For a metric space $(Y,d)$, let $M_2(Y)$ be the least $K\ge 0$ such that
\begin{equation}\label{eq:markov}
 \sum_{i,j\in I}\pi_i(P^t)_{ij}d(f(i),f(j))^2
 \le K^2 t\sum_{i,j\in I}\pi_iP_{ij}d(f(i),f(j))^2
\end{equation}
for every such chain, every map $f\colon I\to Y$ and every integer
$t\ge1$. We allow $M_2(Y)=\infty$. A tree is equipped with the
path metric arising from arbitrary positive edge lengths.

Naor, Peres, Schramm and Sheffield proved that trees have uniformly
bounded Markov type $2$ constants \cite[Theorem~1.4]{NPSS}.
They reported the bounds $\sqrt{3}\le \sup_T M_2(T)\le 8$
and asked for the precise value \cite[Section~8, question~6]{NPSS}.

\begin{theorem}\label{thm:main}
Over all trees $T$ one has $\displaystyle\sup_T M_2(T)=2\sqrt{2}$.
The same supremum is obtained using only finite trees.
\end{theorem}

As in \cite[Lemma~5.2]{NPSS} and \cite[Theorem~13.14]{LP}, we
control distances by considering the heights of a chain relative to a
root. Each transition is assigned the highest point of its geodesic,
so arbitrary jumps are allowed. The main step is Lemma~\ref{lem:peak},
which controls the energy of the expected excess of the running maximum
over the initial height. A second independent copy of the maximum
provides a correction term whose symmetrization is exactly the necessary
difference of energies.

For the lower bound the walk is biased towards the leaves.
A change of measure interchanges the upward and downward probabilities
and turns a second moment into an expected record count.
Sections~\ref{sec:upper} and~\ref{sec:lower} together prove
Theorem~\ref{thm:main}. The appendix gives a second calculation of
sharpness by tracking individual letters.

\section{The upper bound}\label{sec:upper}

Let $(X_k)$ be a finite Markov chain with transition matrix $P$ reversible
with respect to the probability vector $\pi$. Use $\mathbb E_i$ for
expectation starting at $i$ and $\mathbb E_\pi$ for stationary expectation.
Write $[B_{ij}]=\sum_{i,j}\pi_iP_{ij}B_{ij}$, so $[B_{ij}]=[B_{ji}]$.
Fix real heights $h_i$ and symmetric edge heights
$H_{ij}\ge\max(h_i,h_j)$. Put
\[
 a_{ij}=H_{ij}-h_i,\qquad d_{ij}=a_{ij}+a_{ji},\qquad
 M_s=\max\big(\{h_{X_0}\}\cup
       \{H_{X_{k-1}X_k}:1\le k\le s\}\big).
\]
With $x_+=\max(x,0)$, set $c_{ij}=a_{ij}^2-(h_j-h_i)_+^2\ge0$.
For $w\ge h_j$ we have
\begin{equation}\label{eq:peak-jump}
 (\max(H_{ij},w)-h_i)^2-(w-h_i)^2\le c_{ij},
\end{equation}
since for $w<H_{ij}$ we subtract at least $(h_j-h_i)_+^2$.
Also $c_{ij}+c_{ji}=a_{ij}^2+a_{ji}^2-(h_i-h_j)^2$.

\begin{lemma}\label{lem:peak}
For each integer $s\ge0$, set $e_i=\mathbb E_i M_s-h_i$. Then
$[(e_i-e_j)^2]\le [a_{ij}^2+a_{ji}^2]$.
\end{lemma}

\begin{proof}
Let $W_i$ have the law of $M_s$ started at $i$, let $W_i'$ be an
independent copy and set $g_i=\mathbb E W_i$. Define
\[
 F_i(w)=(w-h_i)^2-\mathbb E(w-W_i')_+^2 .
\]
This is nondecreasing on $[h_i,\infty)$, since for each $v\ge h_i$
the function $(w-h_i)^2-(w-v)_+^2$ increases up to $v$ and is then
affine with slope $2(v-h_i)$. By $M_{s+1}\ge M_s$, the first step
decomposition and \eqref{eq:peak-jump},
\[
 \mathbb E F_i(W_i)\le \mathbb E_i F_i(M_{s+1})
 =\sum_jP_{ij}\mathbb E F_i(\max(H_{ij},W_j))
 \le\sum_jP_{ij}\big(\mathbb E F_i(W_j)+c_{ij}\big),
\]
as the subtracted term cannot decrease on replacing $W_j$ by
$\max(H_{ij},W_j)$. Thus $[L_{ij}]\le[c_{ij}]$, where
$L_{ij}=\mathbb E F_i(W_i)-\mathbb E F_i(W_j)$.
Using $x_+^2+(-x)_+^2=x^2$ and independent copies in every difference,
\begin{align*}
 L_{ij}+L_{ji}
 &= -2(h_i-h_j)(g_i-g_j)
       +\mathbb E(W_j-W_i')^2
       -\tfrac12\mathbb E(W_i-W_i')^2
       -\tfrac12\mathbb E(W_j-W_j')^2\\
 &= -2(h_i-h_j)(g_i-g_j)+(g_i-g_j)^2\\
 &= (e_i-e_j)^2-(h_i-h_j)^2 .
\end{align*}
Symmetrizing $[L_{ij}]\le[c_{ij}]$ proves the claim.
\end{proof}

\begin{proposition}\label{prop:upper}
For every integer $t\ge1$,
$\mathbb E_\pi(2M_t-h_{X_0}-h_{X_t})^2\le 8t[d_{ij}^2]$.
\end{proposition}

\begin{proof}
Put $A_s=\mathbb E_\pi(M_s-h_{X_0})^2$. By \eqref{eq:peak-jump}
and stationarity, splitting off the first step gives
\begin{align*}
 A_{s+1}-A_s
 &\le [(h_j-h_i)^2+2(h_j-h_i)e_j+c_{ij}]\\
 &= [(h_j-h_i)^2+(h_j-h_i)(e_j-e_i)+c_{ij}]\\
 &\le \tfrac32 [(h_j-h_i)^2]+\tfrac12[(e_j-e_i)^2]+[c_{ij}]\\
 &\le [(h_j-h_i)^2+a_{ij}^2+a_{ji}^2]\le 2[d_{ij}^2].
\end{align*}
Here we used reversibility, Lemma~\ref{lem:peak}, the formula for
$c_{ij}+c_{ji}$, and $h_j-h_i=a_{ij}-a_{ji}$.
Now $A_0=0$. Reversing the stationary path preserves $M_t$, so
$\mathbb E_\pi(M_t-h_{X_t})^2=A_t$. Apply $(x+y)^2\le2x^2+2y^2$
to the two endpoint deficits.
\end{proof}

For a map $f$ into a tree choose a root $o$ and put
$h_i=-d_T(o,f(i))$. Let $H_{ij}$ be minus the distance from $o$
to the last common vertex on the paths from $o$ to $f(i)$ and $f(j)$.
Then $d_{ij}=d_T(f(i),f(j))$. The union of the geodesics joining
successive images is connected and contains the geodesic between the
endpoint images. Hence $H_{X_0 X_t}\le M_t$ and the proposition gives
the required upper bound.

\section{Sharpness by finite weighted trees}\label{sec:lower}

\begin{proposition}\label{prop:lower}
For every $K\ge 0$ satisfying the Markov type $2$ inequality for all
finite weighted trees, $K^2\ge 8$.
\end{proposition}

\begin{proof}
Fix integers $b\ge2$, $t\ge1$, $N\ge2t$ and a real $r>1$. Put
\[
 p=\frac{1}{1+r^2},\qquad q=r^2p,\qquad c=1-r^{-2}.
\]
Use the full rooted $b$-ary tree of depth $N$. A vertex at level $x$
is a word of length $N-x$ in an alphabet of size $b$, so the root has
level $N$. Each edge between levels $x$ and $x+1$ has length
$(r-1)r^x$. Take the vertices as states and use the identity map.
With probability $p$ go to the parent (delete the last letter), and
with probability $q$ go to a uniformly chosen child (append a fresh
uniform letter). Replace unavailable moves by self-loops. Give each
word $w$ at level $x$ the mass
\[
 \pi(w)=Z^{-1} b^{-(N-x)}r^{-2x},\qquad Z=\sum_{x=0}^N r^{-2x}.
\]
For a child $w$ and its parent $v$ we have
$\pi(w)p=\pi(v)q/b$, which verifies detailed balance and stationarity.
Write $D_j$ for the distance between the initial state and the state at
time $j$. Summing the upward contributions and doubling by reversibility
gives
\begin{equation}\label{eq:lower-one}
 Z\mathbb E D_1^2=2Np(r-1)^2.
\end{equation}

Let $S_0=0$ and let $S_j$ be a sum of $j$ independent signs with
probabilities $p,q$ for $+1,-1$ respectively. Write
$M_j=\max_{0\le i\le j}S_i$. Let $\mathbb E_*$ denote expectation
with $p,q$ interchanged. On every sign prefix of length $j$ the ratio
of its interchanged probability to its original probability is
$r^{2S_j}$. In particular $\mathbb E r^{2S_t}=1$. On each path,
\[
 r^{2M_j}-r^{2M_{j-1}}=c\,r^{2S_j}(M_j-M_{j-1}),
\]
since every strict record increases the maximum by one and has
$S_j=M_j$. Taking expectations and summing gives
\begin{equation}\label{eq:lower-record}
 \mathbb E r^{2M_t}=1+c\mathbb E_* M_t
 \ge 1+c\mathbb E_* S_t=1+c(q-p)t .
\end{equation}

Start from any fixed word $w$ at a level $t\le x\le N-t$. Its levels
through time $t$ have law $x+S_j$, since neither boundary can block a
move. Condition on the signs. At a visit to $x+M_t$ the word is the
initial prefix of length $N-x-M_t$. This prefix is never erased.
If either endpoint equals this prefix, it is their deepest common
ancestor. Otherwise the first letter after the prefix in the final
word is the fresh letter appended just after the last visit to
$x+M_t$. It survives because no later move returns to that level.
It is uniform conditional on the signs, hence differs from the
corresponding initial letter with probability $1-1/b$. Thus with
conditional probability at least $1-1/b$ the prefix is the deepest
common ancestor, in which case summing the edge lengths gives
\[
 D_t=r^x(2r^{M_t}-1-r^{S_t}).
\]
For $0<\varepsilon<1$ use $(u-v)^2\ge(1-\varepsilon)u^2-
\varepsilon^{-1}v^2$ and
$\mathbb E(1+r^{S_t})^2\le 2+2\mathbb E r^{2S_t}=4$.
Averaging over the signs and applying \eqref{eq:lower-record} gives
\[
 r^{-2x}\mathbb E(D_t^2\mid w)
 \ge (1-1/b)\bigl(4(1-\varepsilon)c(q-p)t-4/\varepsilon\bigr).
\]
Every indicated level contributes this lower bound to
$Z\mathbb E D_t^2$. The other levels contribute nonnegative terms.
By \eqref{eq:lower-one} and $q=r^2p$ we obtain
\[
 K^2\ge \frac{\mathbb E D_t^2}{t\mathbb E D_1^2}
 \ge \frac{N-2t+1}{N}(1-1/b)
 \left(2(1-\varepsilon)(1+r^{-1})^2-
       \frac{2}{\varepsilon tp(r-1)^2}\right).
\]
For example, take integers $k\ge2$ and set $r=1+1/k$,
$\varepsilon=1/k$, $b=k$, $t=k^4$, $N=k^5$. The error term in
parentheses is $2/(kp)$ and the entire right hand side tends to $8$.
\end{proof}

\appendix
\section{An alternative calculation using letter refreshment}

\begin{proposition}\label{prop:alternative}
If $K\ge 0$ satisfies the Markov type $2$ inequality for every finite
weighted tree, then $K^2\ge 8$.
\end{proposition}

\begin{proof}
Fix integers $b\ge2$, $N>t\ge1$, and $r>1$. Set
\[
 p=(1+r^2)^{-1},\qquad q=r^2p,\qquad \rho=r^{-2},\qquad c=1-\rho.
\]
Use the full $b$-ary tree of depth $N$, with root at level $N$ and
leaves at level $0$. The edge from level $x$ to level $x+1$ has length
$(r-1)r^x$. A state $s=(x,u)$ consists of a level $0\le x\le N$ and an
array $u=(u_1,\ldots,u_N)$ of $N$ letters in $\{1,\ldots,b\}$. Its
image in the tree is the word $u_N u_{N-1}\cdots u_{x+1}$.
With probabilities $p,q$ respectively move up or down one level,
replacing just the letter indexed by the larger of the two levels by
a fresh uniform letter. Replace unavailable moves by self-loops.
Give the state mass $\pi(s)=\rho^x/(Zb^N)$ where
$Z=\sum_{x=0}^N\rho^x$. For each possible upward transition the
forward and reverse probabilities are $p/b$ and $q/b$. Since
$p=\rho q$, this gives detailed balance. Write $D_j$ for the tree
distance from time $0$ to time $j$ in stationarity. Every actual move
crosses a single edge in the image, so by reversibility
\[
 Z\mathbb E D_1^2=2Np(r-1)^2 .
\]

For $1\le a\le N$ let $F_a(x,u)=e_{u_a}-b^{-1}\mathbf 1$ in
$\mathbb R^b$, where $e_i$ denotes the $i$th coordinate vector.
Thus $\|F_a\|^2=1-1/b$ pointwise. We claim that for $a>t$,
\begin{equation}\label{eq:tag}
 Z\mathbb E\|F_a(X_t)-F_a(X_0)\|^2
 \ge 2tp\rho^{a-1}c(1-1/b).
\end{equation}
Here $X_j$ denotes the chain state. Write $P$ for its transition
operator. Induction gives $P^j F_a(x,u)=h_j(x)F_a(x,u)$, where
$h_0=1$ and $h_{j+1}$ is obtained by averaging $h_j$ over one level
move, retaining self-loops and setting the contribution of moves
across $\{a-1,a\}$ to zero. Indeed the latter moves refresh the
letter $u_a$ to a uniform one. In particular $h_j\ge0$, and
\[
 h_j(x)\ge 1-\rho^{a-x}\qquad (j\le x<a).
\]
For the induction step $j+1\le x<a$ both neighboring levels are
available and $x-1\ge j$. The comparison function $1-\rho^{a-x}$
is zero at $a$ and equals its $p,q$ average over $x+1,x-1$ since
$p/\rho+q\rho=1$. This proves the bound.

With the stationary inner product, reversibility and telescoping give
\[
 \mathbb E\|F_a(X_t)-F_a(X_0)\|^2
 =2\langle F_a,(I-P^t)F_a\rangle_\pi
 =2\sum_{j=0}^{t-1}\langle (I-P)F_a,P^jF_a\rangle_\pi .
\]
The function $(I-P)F_a$ equals $pF_a$ at level $a-1$, $qF_a$ at
level $a$, and zero elsewhere. All summands are nonnegative, and
the contribution of level $a-1$ alone gives \eqref{eq:tag} because
$h_j(a-1)\ge c$ for $j<t<a$.

For two states $s=(x,u),s'=(y,v)$ let $m$ be the level of the deepest
common ancestor of their images. For $a>m$ the letters $u_a,v_a$
coincide. In every case the squared difference of the two centered
vectors is at most $2$. Hence
\[
 \frac c2\sum_{a=t+1}^N r^{2a}\|F_a(s)-F_a(s')\|^2
 \le c\sum_{a=1}^m r^{2a}=r^{2m}-1.
\]
The distance is $2r^m-r^x-r^y$. For $0<\varepsilon<1$ its square
is at least $4(1-\varepsilon)r^{2m}-2\varepsilon^{-1}(r^{2x}+r^{2y})$.
Applying the preceding inequalities to $X_0,X_t$, and using
$Z\mathbb E r^{2x}=N+1$ at either endpoint, yields
\[
 Z\mathbb E D_t^2\ge
 4(1-\varepsilon)(N-t)tp c^2r^2(1-1/b)-4(N+1)/\varepsilon.
\]
Dividing by $Zt\mathbb E D_1^2$ gives
\[
 K^2\ge 2(1-\varepsilon)(1-t/N)(1-1/b)(1+r^{-1})^2
 -\frac{2(N+1)}{N\varepsilon tp(r-1)^2}.
\]
For integers $k\ge 2$ take $r=1+1/k$, $\varepsilon=1/k$, $b=k$,
$t=k^4$, $N=k^5$. The right hand side tends to $8$.
\end{proof}

\section{Finite height data}\label{sec:finite}
On a finite nonempty set take real numbers $h_i$ and $H_{ij}$ satisfying
\[
 H_{ii}=h_i,\qquad H_{ij}=H_{ji}\ge h_i,\qquad
 H_{ik}\le\max(H_{ij},H_{jk}).
\]
The distances are $2H_{ij}-h_i-h_j$. A rooted tree gives such data
as in Section~\ref{sec:upper}, since the geodesic from $i$ to $k$
is contained in the union of the two geodesics through $j$.
Conversely, at each distinct height $z$ among the $H_{ij}$, take
the equivalence classes of the indices with $h_i\le z$ under
$H_{ij}\le z$. Each class has a unique containing class at the
next higher height. Connect them by an edge whose length is the
height difference, keeping distinct copies even if their index sets
agree. At the greatest height there is one class, so these edges
form a tree. Put $i$ at its class at height $h_i$. The common
ancestor of $i,j$ closest to the images lies at height $H_{ij}$.
This also permits coincident images.

The transition operator $Pf(i)=\sum_jP_{ij}f(j)$ iterated $t$
times gives the matrix power in \eqref{eq:markov} by induction.
Finite reversible weights can be used without normalization since
both sides scale linearly with them, and zero total mass gives a
trivial inequality.

\end{document}